\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Batch coverage after adversarial replacements and rank errors},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\ind}{\mathbf{1}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Adversarial batch coverage]{Batch coverage after adversarial replacements and rank errors}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\subjclass[2020]{Primary 62G15, 05A15}
\keywords{split conformal prediction, calibration poisoning, simultaneous coverage, rank uncertainty, exchangeability, weighted miscoverage, counting complexity}
\begin{document}
\begin{abstract}
For exchangeable scores, we compute the sharp probability that an adversary forces several batch miscoverage targets simultaneously after calibration replacements and adjacent rank changes. For a given split we also optimize general additive monotone rank losses in polynomial time. Computing the probability of exceeding a binary-encoded weighted threshold is counting-hard even with no perturbation. The unweighted simultaneous calculation uses a staircase area and two layers of integer counts.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Worst weighted loss for each observed rank word & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Counting weighted failures is hard even without an attack & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & Least crossing cost for simultaneous failures & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Finite-sample probabilities and an attack witness & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
A batch may be judged at several operating points. Batch inference under exchangeability is studied in \cite{l}, and robustness to corrupted calibration data in \cite{z}. We use a combinatorial error model in which large moves are charged per replaced observation and small moves per crossed pair.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \a/\h [count=\i] in {1/1,3/1,3/2,5/2,6/6}{
 \foreach \x in {1,...,6}{
 \draw[ash!35] (\x*.65,-\i*.46) rectangle ++(.65,.46);}
 \fill[sea!28] (.65,-\i*.46) rectangle ++(\a*.65,.46);
 \ifnum\a>\h
 \fill[rust!72] (.65+\h*.65,-\i*.46) rectangle ++({(\a-\h)*.65},.46);
 \fi
 \node[left] at (.6,.23-\i*.46){$\i$};}
\draw[cool](1.3,0)--(1.3,-.92)--(1.95,-.92)--(1.95,-1.84);
\draw[hot](.62,-2.05)--(4.6,-2.05);
\node[align=left,anchor=west] at (5,-1){$a=(1,3,3,5,6)$\\replace the last calibration\\$D_{\min}=2+1+3=6$};
\end{tikzpicture}
\caption{Each row counts tests before one calibration. After one replacement the first four original rows face caps $1,1,2,2$. The shaded cells to the right of the staircase must cross. The struck row is free.}\label{fig:key}
\end{figure}
\endgroup
\section{The cost of a common failure}
Sort $n$ calibration and $m$ test scores increasingly, breaking ties by independent continuous marks. A test is missed at rank $k$ if it lies strictly after calibration $k$. Let $a_i$ count tests before the $i$th calibration, so $0\le a_1\le\cdots\le a_n\le m$. Replacements precede swaps and may insert at any rank. Fix targets $(k_j,s_j)$ with $1\le k_j\le n$, $1\le s_j\le m$. Require at least $s_j$ misses at every $k_j$.

Take $0\le b\le n$ integral. For $1\le i\le n-b$ set
\[
 h_i=\min\bigl(\{m\}\cup\{m-s_j:k_j\ge i+b\}\bigr).
\]
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
The least number of adjacent unlike swaps after at most $b$ replacements is
\[
 C(a)=\sum_{i=1}^{n-b}(a_i-h_i)_+.
\]
One optimal attack replaces the last $b$ calibration observations by new minima and clips the retained counts to $h_i$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
After replacements the sorted counts dominate $(0,\ldots,0,a_1,\ldots,a_{n-b})$ entry by entry. Indeed at most $b$ entries can be newly inserted, and the $i$th smallest retained count is at least $a_i$. The vector itself is attainable.

In any target word the count at position $i+b$ must obey every cap imposed at that position or later. One adjacent swap changes a single count by one. This proves the lower bound, including for attacks that move some scores the wrong way.

The caps are nondecreasing. Hence the coordinatewise minimum is a legal vector. Move retained calibrations left in order, stopping at their clipped counts. The preceding calibration is already at a weakly smaller count, so only tests need be crossed. Targets among the new minima are automatic.
\end{proof}

\section{Counting the vulnerable words}
Write $d_i(t)=(t-h_i)_+$ for retained rows and zero otherwise.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
For an integer budget $D\ge0$, set $F_0(t,e)=\ind_{e=0}$ for $0\le t\le m$. Recursively compute
\[
 F_i(t,e)=\sum_{u=0}^t F_{i-1}(u,e-d_i(u)),\qquad 0\le e\le D,
\]
taking negative subscripts in the cost coordinate as zero. The worst simultaneous failure probability under exchangeability equals
\[
 \binom{n+m}n^{-1}\sum_{e=0}^D F_n(m,e).
\]
This takes $O(n(m+1)(D+1))$ integer operations and two layers of storage.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Each binary word has the same probability by uniformity of the marked ranks~\cite{gbr}. Each nondecreasing count vector represents one word, including the unused terminal tests. Induction on the last count gives the number of prefixes of cost $e$ ending at or below $t$. Running sums in $t$ give the complexity. Theorem A gives one measurable optimal attack on each word, so no union bound is involved.
\end{proof}

With two calibrations, two tests, no replacements and targets $(1,2),(2,1)$ the caps are $(0,1)$. The six costs in lexicographic order of count vectors are $0,0,1,1,2,3$. A single crossing doubles the probability from $1/3$ to $2/3$.\begin{remark}
For a large crossing budget it is cheaper to compute the complement. Put $D_{\max}=\sum_i d_i(m)$. Replace each $d_i(u)$ by $d_i(m)-d_i(u)$ and count costs through $D_{\max}-D-1$. These costs correspond precisely to invulnerable words. Thus the cost factor in the operation count may be replaced by $\min(D+1,D_{\max}-D)$ when $D<D_{\max}$. At larger budgets every word is vulnerable.
\end{remark}

\section{An optimizer on an observed split}
Let $y_i$ be the final number of tests before calibration rank $i$. Give that rank reward $g_i(y_i)$ for a nonincreasing function on $\{0,\ldots,m\}$. The loss $\sum_i g_i(y_i)$ includes weighted misses. Put $z=(0^b,a_1,\ldots,a_{n-b})$, where the exponent denotes repetition.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
The largest loss obtainable on a given word is
\[
 \max\left\{\sum_i g_i(y_i):0\le y_1\le\cdots\le y_n,\quad
 y_i\le z_i,\quad \sum_i(z_i-y_i)\le D\right\}
\]
over integer vectors. It takes $O(n(m+1)(1+\min(D,nm)))$ arithmetic operations.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
If an attack starts the swap stage at $x$, Theorem A gives $x\ge z$. Replace its final $y$ by $y\wedge z$. The result is monotone, earns at least as much, and costs at most $\sum_i|x_i-y_i|$ from $z$. Conversely every displayed target is realized by the left moves of Theorem A.

Store $V_i(t,d)$, the best reward through rank $i$ at cost at most $d$ with last count at most $t$. Start at $V_0=0$. For each $d$ take prefix maxima over $u\le t$ of
\[
 g_i(u)+V_{i-1}(u,d-z_i+u)
\]
omitting $u>z_i$ and negative budgets. The cap on $D$ holds since all counts are at most $m$.
\end{proof}

\section{The distributional problem}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
Given positive binary-encoded integer weights $w_i$ and an integer threshold, counting clean rank words for which $\sum_i w_i(m-a_i)$ reaches that threshold is $\#\mathrm P$-complete under polynomial-time Turing reductions. This holds with $m=n/2$. Without perturbations there is a pseudopolynomial algorithm.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
For clarity we give the needed counting subset sum reduction. Start from counting satisfying assignments of three-literal CNF, using counting complexity as in \cite{fh}. In detail, a polynomial-time witness test has a polynomial Boolean circuit. Introduce one variable for each gate and encode each fan-in-two gate equivalence and the accepting output by clauses of size at most three. Each accepted witness has a unique extension. In base ten give each variable two numbers with digit one in its variable column and clause digits counting literals satisfied by its corresponding value. Give each clause slack numbers with digits one and two in its column. Targets are one per variable and four per clause. Every satisfying assignment has unique slack choices, an unsatisfied clause is impossible to fill, and even taking all numbers produces no carry. Given $k$ positive integers $v_j$ and target $V$ between zero and their sum, take $m=k,n=2k$. Choose a base $B>1+k\sum v_j$. Make the $2k$ denominations
\[
 B^j,\quad B^j+v_j,\qquad 1\le j\le k .
\]
List them in strictly decreasing order $W_i$, append $W_{n+1}=0$ and set $w_i=W_i-W_{i+1}$. For $a_0=0$,
\[
 \sum_i w_i a_i=\sum_i W_i(a_i-a_{i-1}).
\]
Thus words correspond to nonnegative multiplicities of the denominations using at most $k$ coins. The remaining tests follow the last calibration. At sum $\sum_j B^j+V$ no digit carries are possible. Each pair contributes one coin and the low digit chooses precisely a subset summing to $V$. Bit lengths are polynomial. Two consecutive threshold calls for the complementary miss sum recover the equality count. A rank word itself certifies membership.

For the algorithm of Theorem B use costs $w_i u$ for all rows and count through the complementary budget $m\sum_i w_i$ minus the target, handling negative budgets by zero. Exchangeability turns any such count into a probability by division by the binomial coefficient.
\end{proof}
\Needspace{6\baselineskip}\section{Questions}
Can weighted exceedance probabilities be approximated to relative error in polynomial time in the presence of adjacent swaps? How does the optimal common attack change when replacements are required to preserve a vector of stratum counts at every monitored rank?


\begin{thebibliography}{10}
\bibitem{l} Y. Lee, E. Tchetgen Tchetgen and E. Dobriban, \emph{Batch predictive inference}, \href{https://arxiv.org/abs/2409.13990}{arXiv:2409.13990}.
\bibitem{z} S. H. Zargarbashi, M. S. Akhondzadeh and A. Bojchevski, \emph{Robust yet efficient conformal prediction sets}, \href{https://proceedings.mlr.press/v235/h-zargarbashi24a.html}{PMLR 235 (2024)}, 17123--17147.
\bibitem{fh} L. G. Valiant, \emph{The complexity of enumeration and reliability problems}, SIAM J. Comput. 8 (1979), 410--421.
\bibitem{gbr} U. Gazin, G. Blanchard and E. Roquain, \emph{Transductive conformal inference with adaptive scores}, \href{https://proceedings.mlr.press/v238/gazin24a.html}{Proc. Mach. Learn. Res. 238 (2024)}, 1504--1512.
\end{thebibliography}
\end{document}